\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{booktabs}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\definecolor{cellc}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Alternating arm exponents of critical planar random-cluster models},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, FK percolation, arm exponents, conformal loop ensemble, multiple SLE}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\Hh}{\mathbb H}
\newcommand{\1}{\mathbf 1}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\CR}{\operatorname{CR}}

\newcommand{\cZ}{\mathcal Z}
\newcommand{\cR}{\mathcal R}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal F}
\newcommand{\cX}{\mathcal X}
\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Alternating arm exponents of critical\\ planar random-cluster models}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25596285}}
\begin{document}
\maketitle
\begin{abstract}
We consider the critical random-cluster model on the square lattice with cluster weight \(1\le q<4\). We show that the probability of \(2j\) disjoint arms between the boundaries of two concentric boxes of radii \(r<R\), alternately open and dual-open, is \((r/R)^{A+o(1)}\) with \(A=(16j^2-(4-\kappa)^2)/(8\kappa)\) and \(\kappa=4\pi/\arccos(-\sqrt q/2)\), for every \(j\ge1\). For the nested conformal loop ensemble \(\CLE_\kappa\) in the plane, \(4<\kappa\le6\), the corresponding probability is of order \((r/R)^A\) up to constants. The proof uses the convergence of the loops of the model to \(\CLE_\kappa\), a theorem from a preprint in the OpenAI Math Release. It is not yet refereed, and a public audit disputes its proof. We also use three theorems on multiple \(\SLE_\kappa\) and \(\CLE_\kappa\) from a preprint of Ambrosio, Miller and Yuan. The new part is an estimate for multiple \(\SLE_\kappa\) that is uniform in the starting points of the curves. In the upper bound it makes a separation of the arms at the outer boundary unnecessary.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(1\le q<4\), and let \(\phi\) be the random-cluster measure with cluster weight \(q\) on the square lattice \(\Z^2\) at the critical point \(p_c=\sqrt q/(1+\sqrt q)\) \cite{BDC}. It is unique \cite{DST}. The dual edge \(e^*\) of an edge \(e\) is called open if \(e\) is closed. Let \(\Lambda_n=[-n,n]^2\). For \(j\ge1\) and integers \(1\le r\le R\) let \(\mathcal A_{2j}(r,R)\) be the event that there are \(2j\) disjoint paths between \(\partial\Lambda_r\) and \(\partial\Lambda_R\) which, in counterclockwise order, consist alternately of open edges and of open dual edges. These paths are called arms. For other radii we take integer parts. Let \(\pi_{2j}(r,R)=\phi(\mathcal A_{2j}(r,R))\), and let \(r_j\) be the smallest \(r\) for which \(\mathcal A_{2j}(r,R)\) is not empty for every \(R\ge r\). Set
\begin{equation}\label{eq:A}
\kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6],\qquad A_{2j}=\frac{16j^2-(4-\kappa)^2}{8\kappa}.
\end{equation}

\begin{theorem}\label{th:main}
Let \(1\le q<4\) and \(j\ge1\). Then
\[
\pi_{2j}(r,R)=\Bigl(\frac rR\Bigr)^{A_{2j}+o(1)},
\]
where \(o(1)\) tends to zero as \(R/r\to\infty\), uniformly in \(r\ge r_j\). Moreover there are \(0<c<C<\infty\), which depend on \(q\) and \(j\), such that for \(0<\rho\le\frac14\)
\begin{equation}\label{eq:fixed}
c\,\rho^{A_{2j}}\le\liminf_{R\to\infty}\pi_{2j}(\rho R,R)\le\limsup_{R\to\infty}\pi_{2j}(\rho R,R)\le C\rho^{A_{2j}}.
\end{equation}
\end{theorem}

For example, the exponents for \(j=2\) and \(j=3\) are \(5/4\) and \(35/12\) for \(q=1\), \(35/24\) and \(10/3\) for \(q=2\), and \(33/20\) and \(56/15\) for \(q=3\). For \(j=1\) the exponent is \(1-\kappa/8\).

The second result is about the scaling limit. For \(0<s<t\) and a collection of loops in the plane let \(X(s,t)\) be the number of arcs of loops which join the boundaries of the boxes \([-s,s]^2\) and \([-t,t]^2\) in the region between them. It is the number of crossings of this region by the loops.

\begin{theorem}\label{th:cle}
Let \(4<\kappa\le6\) and \(j\ge1\), and let \(\Gamma\) be the nested \(\CLE_\kappa\) in the whole plane. There are \(0<c<C<\infty\) such that
\[
c\,s^{A_{2j}}\le\Prob\bigl(X(s,1)\ge2j\bigr)\le C\,s^{A_{2j}}\qquad\text{for }0<s\le\tfrac12 .
\]
\end{theorem}

\subsection{Earlier work}\label{sec:earlier}

The exponents were predicted by Saleur and Duplantier \cite{SD} and by Aizenman, Duplantier and Aharony \cite{ADA}. For site percolation on the triangular lattice Smirnov and Werner \cite{SmW} proved the corresponding statement. For \(q=1\), that is, for bond percolation on \(\Z^2\), Corollary~1.3 of the preprint \cite{OAI} gives the exponents of all alternating events with an even number of arms, for a fixed inner radius. That preprint makes no claim about arm exponents for \(q\ne1\). For \(j=1\) and \(1\le q<4\) the preprint \cite[Lemma~5.5 and Proposition~7.3]{OAI3}, which builds on \cite{OAI}, gives the exponent and bounds up to constants. So this case is not new.

For \(q=2\) Wu \cite[Theorem~4]{WuP} states the exponents for all \(j\). Gao, Nolin and Qian \cite[Remark~6.3]{GNQ} found a gap in the proof of the upper bounds there (Proposition~3 of \cite{WuP}). Proofs for \(q=2\) and \(j=2\), \(3\) were given in \cite{PeiFI,PeiSI}. For \(1<q<4\) the case \(j=2\) was treated in \cite{PeiF} and the case \(q=j=3\) in \cite{PeiS}. For \(1<q<4\) the lower bound in Theorem~\ref{th:main} is known for all \(j\) \cite{PeiM}. All of these papers assume convergence to \(\SLE\) or \(\CLE\) where it is not known from refereed work. We are not aware of a proof of the upper bound for \(j\ge4\) and \(1<q<4\), nor for \(j=3\) and \(1<q<4\) with \(q\ne2\), \(3\).

For \(\kappa\le4\) Feng, Wu and Yang \cite[Theorem~1.2]{FWY} determined the asymptotics of the probability that all curves of a multiple \(\SLE_\kappa\) come close to a given point. The ratio \(G_\alpha\) in \eqref{eq:G} below is their Green's function, and its numerator is the partition function of the many-sided radial \(\SLE\) of Healey and Lawler \cite{HL}. The connection with Dyson's circular ensemble goes back to Cardy \cite{Ca}. For two curves the asymptotics were found by Zhan \cite{Zh} for all \(\kappa<8\). For three curves and \(4<\kappa<8\) there is an upper bound in \cite{PeiSI}. In the present paper only the order of the probability is needed, but it is needed uniformly in the starting points.

\subsection{What the results rest on}\label{sec:status}

\paragraph{The convergence theorem.} Both theorems use Theorem~1.1(ii) of the preprint \cite{OAI}: for \(1\le q<4\) the loops of the critical model in the plane converge to the nested whole-plane \(\CLE_\kappa\). This preprint has not been refereed. A later preprint from the same release \cite{OAI2} states the same theorem for \(1\le q\le4\). Its proof uses the same disputed estimate, so it is not an independent confirmation. The audit reports no gap in this later manuscript, but notes that it could not check the argument of Section~9 line by line. That the objection applies there too is our own conclusion. We take the theorem as given.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}. AI readers examined this objection for us. The first two agreed with the audit. The later ones did not, and neither do we. The function contains two insertions, each of which is a sum over the position of a marked step on a lattice path. After taking differences only finitely many positions remain, and an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size, and in the copies which are reflected an odd number of times the text gives no bound for this sum. So the argument, as written, does not give a power saving for the function itself. The estimate (9.7) is derived in our note \cite[Sections~3--5]{Saving} from other statements of \cite{OAI}, which the note does not prove, and Section~6 of the note answers the objection. The points in the proof of Theorem~1.1(ii) of \cite{OAI} for which we found that a repair is needed are listed in Section~8 of the note. The list need not be complete. The estimate is disputed, and all results of the present paper depend on it. AI tools also checked the whole proof of Theorem~1.1(ii) in \cite{OAI}, taking the published results used there for granted. They found several points that need repairs, none of which, in our view, affects the statement. These checks were made by AI tools only, and they do not replace peer review.

\paragraph{Other inputs.} We use three theorems on multiple \(\SLE\) and partially explored \(\CLE\) from the preprint \cite{AMY} of Ambrosio, Miller and Yuan, which has not been refereed as far as we know. An AI-assisted check of these theorems found points that need repairs, none of which in our view affects them. All other inputs are published in journals. They are listed in Section~\ref{sec:inputs}.

\subsection{Idea of the proof}

Two neighbouring arms of different colours are separated by an arc of a loop. So \(2j\) alternating arms correspond to \(2j\) crossings of the annulus by loops. Explore the loops from outside until they hit a box \(Q\) of side of order one. If this gives exactly \(2j\) ends, then by \cite{AMY} the rest of these loops is a multiple \(\SLE_\kappa\) with \(j\) curves in a simply connected domain \(W\supset Q\), and we need the probability that all \(j\) curves reach a small box. Follow the curves one after another from all \(2j\) ends. For a single \(\SLE_\kappa\) such an estimate comes from a martingale. In our case the martingale is \(\CR^{-A_{2j}}G_\alpha\), where \(\CR\) is the conformal radius seen from the origin and \(G_\alpha\) is a function of the \(2j\) harmonic coordinates of the ends. The main point is that \(G_\alpha\) is bounded (Lemma~\ref{le:compare}). We deduce this from the non-collision of the circular Dyson process, without any formula for the pure partition functions. Hence the upper bound does not depend on where the ends are, and no separation of the arms on the outer side is needed.

Two things remain. First, \(G_\alpha\) is not bounded from below when two ends are close to each other. So we need that the ends on the small box are separated with probability close to one. This follows from the known exponent \(2\) of the three-arm event in a half-plane \cite{DMT}. Second, the exploration can give more than \(2j\) ends. Then more than \(2j\) crossings exist down to some scale, which is less likely. A sum over this scale, together with an induction on the number of crossings from large numbers downwards, gives the upper bound in Theorem~\ref{th:cle}. The lower bound uses the same martingale.

The separation of arms in general is the subject of a recent preprint by Gassmann, Manolescu and Mohanarangan \cite{GMM}. We do not use that preprint.

\section{Loops, arms and inputs}

\subsection{Loops on the lattice}

Let \(\phi_\delta\) be the measure \(\phi\) on the lattice \(\delta\Z^2\). The dual lattice has a vertex in the centre of each face. A \emph{tile} is a square whose diagonals are an edge \(e\) and its dual edge \(e^*\). It has two primal and two dual corners, and exactly one of the diagonals is open. A \emph{tile side} joins a primal and a dual vertex. The loops of the model separate open and dual-open clusters. They cross each tile side once, at its midpoint, and never cross an open diagonal. Let \(\Gamma_\delta\) be the collection of all loops. All loops are finite \cite{DST}.

Let \(\nn x\) be the maximum norm, \(Q_s=\{\nn x<s\}\) and \(Q_s(v)=v+Q_s\). An \((s,t)\)-\emph{strand} of a collection of loops is an arc of a loop with one end on \(\partial Q_t\), the other end on \(\partial Q_s\), and all other points in \(Q_t\setminus\cl{Q_s}\). Its end on \(\partial Q_s\) is called its \emph{tip}. Let \(X(s,t)\) be the number of \((s,t)\)-strands, and write \(X_\delta(s,t)\) for the loops \(\Gamma_\delta\). Then
\begin{equation}\label{eq:mono}
X(s',t')\le X(s,t)\qquad\text{if }s'\le s<t\le t',
\end{equation}
because an \((s',t')\)-strand contains an \((s,t)\)-strand. On each loop the strands towards \(\partial Q_s\) and away from it alternate, so \(X(s,t)\) is even if it is finite.

Let \(\mathcal A^\delta_{2j}(s,t)\) be the event that there are \(2j\) disjoint alternating arms between \(\partial Q_s\) and \(\partial Q_t\) on \(\delta\Z^2\). Here an arm is a path of edges, or of dual edges, which meets both \(\partial Q_s\) and \(\partial Q_t\). The order is the order of crossings of the region between \(\partial Q_s\) and \(\partial Q_t\), one chosen in each path. Other conventions at the two boundaries change the radii by at most \(\delta\), and this plays no role below.

\begin{lemma}\label{le:arms}
Let \(t-s\ge20\delta\). If \(X_\delta(s,t)\ge2j\), then \(\mathcal A^\delta_{2j}(s+5\delta,t-5\delta)\) occurs. If \(\mathcal A^\delta_{2j}(s,t)\) occurs, then \(X_\delta(s+5\delta,t-5\delta)\ge2j\).
\end{lemma}

\begin{proof}
Let \(a\) and \(b\) be simple closed curves which consist of tile sides and go around the origin in \(\{s+2\delta<\nn x<s+4\delta\}\) and in \(\{t-4\delta<\nn x<t-2\delta\}\). Let \(c_1,\dots,c_m\) be the arcs of loops which join \(a\) and \(b\) in the closed region \(\mathbb A\) between \(a\) and \(b\), in counterclockwise order.

Suppose that \(X_\delta(s,t)\ge2j\). Then \(m\ge2j\). The primal corners of the tile sides crossed by \(c_i\) lie on one side of \(c_i\) and are joined by open edges in the tiles which \(c_i\) visits. The dual corners lie on the other side and are joined in the same way. Let \(a_i\) be the part of \(a\) between the tile sides crossed by \(c_i\) and \(c_{i+1}\), with indices modulo \(m\). An arc of a loop that enters \(\mathbb A\) through a tile side of \(a_i\) cannot cross \(c_i\) or \(c_{i+1}\), and it does not reach \(b\). So it returns to \(a_i\). Hence \(a_i\) consists of an even number of tile sides, and its two end vertices have the same colour. So the sides of \(c_i\) and \(c_{i+1}\) which face each other have the same colour, and this colour alternates with \(i\). In the sector between \(c_i\) and \(c_{i+1}\) we take the path along \(c_i\). These \(m\ge2j\) paths are disjoint and alternate, and they are within \(\delta\) of \(\mathbb A\).

Suppose that \(\mathcal A^\delta_{2j}(s,t)\) occurs. An arm meets \(a\) and \(b\) only in vertices of its own colour. The part of the arm from its last vertex on \(a\) before it first reaches \(b\) is a path in \(\mathbb A\). Two consecutive arms have different colours. So the part of \(a\) between their vertices has an odd number of tile sides, and at least one of the arcs of loops which enter \(\mathbb A\) through these tile sides does not return to them. It cannot cross the arms, so it reaches \(b\) in the sector between the two arms. This gives \(m\ge2j\), and \(X_\delta(s+5\delta,t-5\delta)\ge m\).
\end{proof}

\subsection{Inputs}\label{sec:inputs}

For the lattice model we use the domain Markov property, positive association and monotonicity in the boundary conditions, and the following results. In \ref{I:rsw} to \ref{I:quasi} the mesh is \(1\).

\begin{enumerate}[label=(I\arabic*)]
\item\label{I:oai} \cite[Theorem~1.1(ii)]{OAI} As \(\delta\to0\), \(\Gamma_\delta\) converges in law to the nested whole-plane \(\CLE_\kappa\) \(\Gamma\). The distance of two collections is at most \(\varepsilon\) if there is a bijection between parts of them such that matched loops have uniform distance at most \(\varepsilon\), up to reparametrization, and all unmatched loops have diameter at most \(\varepsilon\), in the spherical metric. The infimum \(d\) of these \(\varepsilon\) is not a metric, but there is a separable metric between \(\frac12d\) and \(d\), namely the infimum of \(\sum_i d(\Gamma_{i-1},\Gamma_i)\) over finite chains. Indeed, let \(\Sigma\) be this sum for a chain. A loop which is matched at every step moves by at most \(\Sigma\), and a loop which is unmatched for the first time at step \(i\) has diameter at most \(d(\Gamma_{i-1},\Gamma_i)+2\sum_{l<i}d(\Gamma_{l-1},\Gamma_l)\le2\Sigma\). So \(d\le2\Sigma\) for the ends of the chain. The metric is separable, because a collection with finitely many loops of diameter larger than \(\varepsilon\) is within \(\varepsilon\) of a finite collection, and finite collections of loops are separable. Hence Skorokhod's theorem applies, and for a given sequence \(\delta\to0\) we can assume that \(d(\Gamma_\delta,\Gamma)\to0\) almost surely. Since \(\phi_\delta\) is invariant under translations by \(\delta\Z^2\), and \(\phi_{\lambda\delta}\) is the image of \(\phi_\delta\) under \(x\mapsto\lambda x\), the law of \(\Gamma\) is invariant under translations and scaling. For every \(\varepsilon>0\) only finitely many loops of \(\Gamma\) have diameter larger than \(\varepsilon\).
\item\label{I:rsw} \cite{DST}, see \cite[(1.2)]{DMT}. There is \(c>0\) such that for all \(n\ge1\) and all boundary conditions on a domain which contains \(\Lambda_{2n}\), with probability at least \(c\) there is an open circuit around \(\Lambda_n\) in \(\Lambda_{2n}\setminus\Lambda_n\). The same holds for the dual.
\item\label{I:mix} \cite[(2.4)]{DMT} There is \(C_{\mathrm{mix}}\) such that for every \(n\), every domain \(D\) containing \(\Lambda_n\), all boundary conditions \(\xi\) on \(D\), and every event \(E\) which depends only on edges in \(\Lambda_{n/2}\), \(\phi^\xi_D(E)\le C_{\mathrm{mix}}\,\phi(E)\). In \cite{DMT} it is shown that \(c\,\phi_D^0(E)\le\phi_D^\xi(E)\le c^{-1}\phi_D^0(E)\). The measure \(\phi\) is an average of measures \(\phi_D^{\xi'}\) on the edges in \(D\), so \(\phi(E)\ge c\,\phi_D^0(E)\), and we can take \(C_{\mathrm{mix}}=c^{-2}\).
\item\label{I:half} \cite[Proposition~6.6, (6.7)]{DMT} The probability that there are three disjoint arms, which are open, dual-open and open in this order, between \(\partial\Lambda_m\) and \(\partial\Lambda_n\) in the upper half-plane is at most \(C(m/n)^2\), for \(1\le m\le n\). By duality the same holds for the colours dual-open, open and dual-open.
\item\label{I:many} \cite[Section~7.1]{DMT} For \(k\ge2\) there are \(C'(k)\) and \(\lambda(k)>0\) with \(\lambda(k)\to\infty\) as \(k\to\infty\), such that for \(1\le m\le n\) the region \(\Lambda_n\setminus\Lambda_m\) is crossed by \(k\) separate arcs of loops with probability at most \(C'(k)(m/n)^{\lambda(k)}\). This is condition (H1) there. After Theorem~7.1 it is deduced from \ref{I:rsw}, uniformly in the boundary conditions on this region, so it also holds for \(\phi\).
\item\label{I:quasi} \cite[Proposition~6.3]{DMT} There is \(c>0\), which depends on \(q\) and \(j\), such that \(\pi_{2j}(r,R)\ge c\,\pi_{2j}(r,n)\,\pi_{2j}(n,R)\) for \(r_j\le r\le n\le R\). For alternating colours see also \cite{WuI}.
\end{enumerate}

For the \(\CLE\) we use the following results. The notation in \ref{I:amy} is explained in Section~\ref{sec:sle}.

\begin{enumerate}[resume*]
\item\label{I:gmq} \cite[Lemma~2.9]{GMQ} Let \(\gamma\) be the first loop of \(\Gamma\) around \(0\) such that the branch towards \(0\) of the exploration of \(\Gamma\) finishes its part of \(\gamma\) after time \(t_0\). Let \(D^*\) be the component of \(\C\setminus\gamma\) which contains \(0\). Given \(\gamma\) and all loops which are not contained in \(D^*\), the loops in \(D^*\) form a nested \(\CLE_\kappa\) in \(D^*\). As \(t_0\to-\infty\), the probability that \(D^*\) contains a given compact set tends to one, by scale invariance.
\item\label{I:amy} \cite[Theorems~1.3, 1.6 and 1.12]{AMY} Existence, uniqueness and Markov property of the multiple \(\SLE_\kappa\) with a given link pattern, and the law of a partially explored \(\CLE_\kappa\).
\item\label{I:wu} \cite[Propositions~3.6 and 6.10 of the arXiv version]{WuH} The law of one of two curves, see the appendix.
\end{enumerate}

For \(\SLE_\kappa\) we use the domain Markov property, reversibility \cite{MS} and the description by a radial Loewner chain \cite{SW}.

\subsection{Passage to the limit}

Parametrize each loop \(\gamma\) of \(\Gamma\) by a circle of length one, and let \(\mathcal E\) be the countable random set of all numbers \(\min_I\nn\gamma\) and \(\max_I\nn\gamma\), where \(I\) runs over the arcs with rational end points. By Fubini's theorem, for almost every \(\vartheta>0\) it holds almost surely that no number \(\vartheta2^{-k}\), \(k\ge0\), belongs to \(\mathcal E\).

\begin{lemma}\label{le:limit}
Suppose that \(d(\Gamma_\delta,\Gamma)\to0\) and \(s,t\notin\mathcal E\), \(0<s<t\). Then \(X(s,t)<\infty\), and for all small \(\delta\) we have \(X_\delta(s,t)=X(s,t)\), and the strands can be matched such that their tips converge.
\end{lemma}

\begin{proof}
There is \(b>0\) such that a loop which carries a strand has diameter at least \(b\) in the spherical metric. Only finitely many loops of \(\Gamma\) have diameter at least \(b/2\). For small \(\delta\) each of them is matched, and every loop of \(\Gamma_\delta\) which carries a strand is matched with one of them. So it is enough to consider parametrized loops \(\gamma_\delta\to\gamma\) which converge uniformly. Let \(g=\nn\gamma\) and \(g_\delta=\nn{\gamma_\delta}\). (As distances are measured in the spherical metric, we replace \(\nn x\) by \(\min(\nn x,2t)\), which is continuous on the sphere.) The strands of \(\gamma\) correspond to the parameter intervals with values \(s\) and \(t\) of \(g\) at the ends and \(s<g<t\) in the interior. Their lengths are bounded from below by uniform continuity, so there are finitely many. Let \([u,v]\) be one of them, with \(g(u)=t\), say. Near \(u\) outside of \([u,v]\) there are points with \(g>t\), since otherwise \(t\in\mathcal E\). In the same way there are points with \(g<s\) near \(v\) outside of \([u,v]\). So for small \(\delta\) there is a strand of \(\gamma_\delta\) whose parameter interval is close to \([u,v]\).

Conversely, the parameter intervals of strands of \(\gamma_\delta\) have lengths bounded from below. A limit \([u,v]\) of them satisfies \(g(u)=t\), \(g(v)=s\) and \(s\le g\le t\), or the same with \(u\) and \(v\) exchanged. In the interior \(g\) does not take the values \(s\) and \(t\), since they would be in \(\mathcal E\). So \([u,v]\) belongs to a strand of \(\gamma\). Two disjoint intervals whose lengths are bounded from below cannot have the same limit.
\end{proof}

For \(s<s_1<t_1<t\) there are numbers \(s'\in(s,s_1)\) and \(t'\in(t_1,t)\) which almost surely do not belong to \(\mathcal E\). So \eqref{eq:mono} and Lemma~\ref{le:limit} give
\begin{equation}\label{eq:semi}
\limsup_{\delta\to0}\phi_\delta(X_\delta(s,t)\ge2j)\le\Prob(X(s_1,t_1)\ge2j),\qquad
\liminf_{\delta\to0}\phi_\delta(X_\delta(s_1,t_1)\ge2j)\ge\Prob(X(s,t)\ge2j).
\end{equation}

\section{Multiple SLE}\label{sec:sle}

Let \(4<\kappa\le6\) and \(h=\frac{6-\kappa}{2\kappa}\in[0,\frac14)\).

\subsection{Pure partition functions}

Let \(W\ne\C\) be a simply connected domain, \(N\ge1\), and let \(x_1,\dots,x_{2N}\) be distinct prime ends of \(W\) in counterclockwise order, called \emph{marks}. A \emph{link pattern} \(\alpha\) is a partition of \(\{1,\dots,2N\}\) into pairs, called links, which can be joined by disjoint curves in \(W\). Let \(\LP_N\) be the set of link patterns. By \cite[Theorem~1.3]{AMY} there is a unique law \(P_\alpha=P_\alpha^{(W;x)}\) of \(N\) curves which join the marks according to \(\alpha\), such that for every link \(\{a,b\}\) the marks \(x_a\) and \(x_b\) are on the boundary of a component \(W'\) of the complement of the other curves, the curve between them is contained in \(\cl{W'}\), and given the other curves it is a chordal \(\SLE_\kappa\) in \(W'\). This law is conformally invariant. It has the following Markov property. Follow the curve from \(x_i\) until a stopping time \(\tau\), and let \(W_\tau\) be the component of the rest of \(W\) with the tip on its boundary towards which the curve continues. Given the curve up to time \(\tau\), the rest of the curve and the curves in \(\cl{W_\tau}\) have the law \(P_{\alpha'}\) in \(W_\tau\), where the marks are the tip and the other marks on \(\partial W_\tau\), and \(\alpha'\) is the induced pattern.

For \(\theta\in\R^{2N}\) with \(\theta_1<\dots<\theta_{2N}<\theta_1+2\pi\) consider the unit disk \(\D\) with the marks \(e^{i\theta_1},\dots,e^{i\theta_{2N}}\). Let \(\mathcal T_{2N}\) be the set of these \(\theta\). For \(i\ne k\) put
\[
s_{ik}=\sin\tfrac{\theta_k-\theta_i}2,\qquad c_{ik}=\cot\tfrac{\theta_k-\theta_i}2,
\qquad
\cR_i=\frac\kappa2\partial_i^2+\sum_{k\ne i}\Bigl(c_{ik}\partial_k-\frac h{2s_{ik}^2}\Bigr).
\]

\begin{proposition}\label{pr:Z}
For every \(N\ge1\) and \(\alpha\in\LP_N\) there is a smooth positive function \(\cZ_\alpha\) on \(\mathcal T_{2N}\), which is invariant under rotations \(\theta_i\mapsto\theta_i+u\) and \(\theta\mapsto(\theta_2,\dots,\theta_{2N},\theta_1+2\pi)\) with the indices in \(\alpha\) shifted, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \(\sum_{i=1}^{2N}\cR_i\cZ_\alpha=-2N\lambda_1\cZ_\alpha\), where \(\lambda_1=\frac{(\kappa-6)(\kappa-2)}{8\kappa}\).
\item Let \(\{i,b\}\in\alpha\), let \(\eta\) be a chordal \(\SLE_\kappa\) in \(\D\) from \(e^{i\theta_i}\) to \(e^{i\theta_b}\) with law \(\mathbf Q\), and let \(\cF_t\) be generated by \(\eta[0,t]\). Let \(D_t\) be the component of \(\D\setminus\eta[0,t]\) which contains \(0\), and let \(g_t:D_t\to\D\) be conformal with \(g_t(0)=0\) and \(g_t'(0)=e^t\), where the time is chosen such that this is possible. As long as all marks are on \(\partial D_t\), let \(e^{i\Theta^k_t}\) be the image of the \(k\)-th mark and \(e^{i\Theta_t^i}\) that of the tip. Then on \(\cF_t\), and on the event that all marks are on \(\partial D_t\), the law of the curve from \(x_i\) under \(P_\alpha\) has the density
\begin{equation}\label{eq:density}
\frac{L_t}{L_0},\qquad L_t=\prod_{k\ne i,b}|g_t'(e^{i\theta_k})|^h\ \frac{\cZ_\alpha(\Theta_t)}{S(\Theta_t)},\qquad S(\theta)=|2s_{ib}|^{-2h},
\end{equation}
with respect to \(\mathbf Q\).
\end{enumerate}
\end{proposition}

These functions are the pure partition functions. The proposition is known in large parts, see \cite{PW,FLPW}. We give a proof in the appendix.

\subsection{The comparison}

Let
\[
\Psi(\theta)=\prod_{1\le i<k\le2N}|2s_{ik}|^{2/\kappa},\qquad\lambda_N=\frac{4N^2-1}{2\kappa}.
\]

\begin{lemma}\label{le:identity}
\(\cR_i\Psi=-\lambda_N\Psi\) for all \(i\), and \(\cR_iS=-\lambda_1S\) if \(N=1\) and \(S=|2s_{12}|^{-2h}\). Moreover \(\lambda_N-\lambda_1=A_{2N}\).
\end{lemma}

\begin{proof}
Fix \(i\) and write \(c_k=c_{ik}\). For \(k\ne l\), different from \(i\), the addition theorem gives
\begin{equation}\label{eq:cot}
\cot\tfrac{\theta_k-\theta_l}2\,(c_k-c_l)=-(1+c_kc_l).
\end{equation}
We have \(\partial_i\log\Psi=-\frac1\kappa\sum_kc_k\), \(\partial_i^2\log\Psi=-\frac1{2\kappa}\sum_k(1+c_k^2)\) and \(\partial_k\log\Psi=\frac1\kappa\bigl(c_k+\sum_{l\ne i,k}\cot\frac{\theta_k-\theta_l}2\bigr)\). With \(p=2N-1\) and \eqref{eq:cot},
\[
\frac{\cR_i\Psi}\Psi=-\frac14\sum_k(1+c_k^2)+\frac1{2\kappa}\Bigl(\sum_kc_k\Bigr)^2+\frac1\kappa\sum_kc_k^2-\frac1\kappa\sum_{k<l}(1+c_kc_l)-\frac h2\sum_k(1+c_k^2).
\]
The mixed products cancel. The coefficient of \(\sum c_k^2\) is \(\frac3{2\kappa}-\frac14-\frac h2=0\), and the constant is \(-p(\frac14+\frac h2)-\frac{p(p-1)}{2\kappa}=-\frac{p(p+2)}{2\kappa}=-\lambda_N\). For \(N=1\) and \(c=c_{12}\) we have \(\partial_1\log S=hc\), \(\partial_1^2\log S=\frac h2(1+c^2)\) and \(\partial_2\log S=-hc\), so
\[
\frac{\cR_1S}S=\frac{\kappa h}4(1+c^2)+\frac{\kappa h^2}2c^2-hc^2-\frac h2(1+c^2)=\frac{h(\kappa-2)}4=-\lambda_1,
\]
because \(\frac\kappa4+\frac{\kappa h}2=\frac32\). The last claim is a computation.
\end{proof}

Set
\begin{equation}\label{eq:G}
G_\alpha=\frac\Psi{\cZ_\alpha}\qquad\text{on }\mathcal T_{2N}.
\end{equation}

\begin{lemma}\label{le:compare}
For every \(N\ge1\) there is \(C_N<\infty\) with \(G_\alpha\le C_N\) on \(\mathcal T_{2N}\) for all \(\alpha\in\LP_N\).
\end{lemma}

\begin{proof}
Put \(n=2N\), \(A=A_{2N}\) and \(g=\cZ_\alpha/\Psi>0\). We have to bound \(g\) from below. The first-order part of \(\sum_i\cR_i\) is \(\sum_kb_k\partial_k\) with \(b_k=\sum_{i\ne k}c_{ik}=\kappa\,\partial_k\log\Psi\). So by Proposition~\ref{pr:Z}(i) and Lemma~\ref{le:identity}
\begin{equation}\label{eq:dyson}
\cL g=2NA\,g,\qquad\cL=\frac\kappa2\sum_k\partial_k^2+2\sum_kb_k\partial_k,\qquad b_k=\sum_{i\ne k}\cot\tfrac{\theta_k-\theta_i}2 .
\end{equation}
\(\cL\) is the generator of the diffusion \(d\Theta^k=\sqrt\kappa\,dB^k+2b_k(\Theta)\,dt\), Dyson's Brownian motion on the circle with parameter \(\beta=8/\kappa>1\). Let
\[
F=-\sum_{i<k}\log|s_{ik}|\ge0,\qquad T=\sum_{i\ne k}c_{ik}^2 .
\]
Then \(\partial_kF=-\frac12b_k\) and \(\sum_k\partial_k^2F=\frac14\sum_{i\ne k}s_{ik}^{-2}=\frac14(n(n-1)+T)\). For three different indices the three products of two cotangents in \(\sum_kb_k^2\) add up to \(-1\), by the identity \(\cot x\cot y+\cot y\cot z+\cot z\cot x=1\) for \(x+y+z=0\). So \(\sum_kb_k^2=T-2\binom n3\), and
\[
\cL F=\frac{\kappa n(n-1)}8+2\binom n3-\Bigl(1-\frac\kappa8\Bigr)T .
\]
If \(m\) is the minimum of the \(|s_{ik}|\), then \(F\le\binom n2\log\frac1m\) and \(T\ge2m^{-2}-2\). Hence there are positive constants \(C_1\), \(c_1\), \(c_2\), which depend on \(\kappa\) and \(n\), with
\[
\cL F\le C_1-c_1e^{c_2F}.
\]
In particular the diffusion does not explode, since \(F\) tends to infinity at the boundary of \(\mathcal T_n\).

Let \(w(x)=(1-e^{-c_2x})/c_2\). This function is increasing and concave, so \(\cL(w\circ F)\le e^{-c_2F}\cL F\le C_1e^{-c_2F}-c_1\). As \(0\le w\le1/c_2\), it follows for every starting point that
\[
-\frac1{c_2}\le\int_0^t\bigl(C_1\E e^{-c_2F(\Theta_u)}-c_1\bigr)\,du .
\]
With \(t_0=2/(c_1c_2)\) we get \(\int_0^{t_0}\E e^{-c_2F(\Theta_u)}du\ge1/(c_2C_1)\). So for some \(u\le t_0\) the expectation is at least \(\epsilon:=c_1/(2C_1)\). Choose \(\ell\) with \(e^{-c_2\ell}=\epsilon/2\). Then \(\Prob(F(\Theta_u)\le\ell)\ge\epsilon/2\). Here \(u\) may depend on the starting point, but \(t_0\), \(\epsilon\) and \(\ell\) do not.

By \eqref{eq:dyson}, \(e^{-2NAt}g(\Theta_t)\) is a positive local martingale and hence a supermartingale. So
\[
g(\theta)\ge e^{-2NAt_0}\,\frac\epsilon2\,\min_{\{F\le\ell\}}g .
\]
The set \(\{F\le\ell\}\) is compact up to rotations, and \(g\) is positive, continuous and invariant under rotations. So the right side is a positive constant.
\end{proof}

\subsection{Following all strands}

Let \(W\) be a simply connected domain with \(2N\) marks as above, and let \(0\in W\). Write \(\CR(W)\) for the conformal radius of \(W\) seen from \(0\). Map \(W\) to \(\D\) by a conformal map which fixes \(0\). The images of the marks define a point \(\theta(W;x)\in\mathcal T_{2N}\) up to rotation, and we write \(G_\alpha(W;x)=G_\alpha(\theta(W;x))\). Let \(\alpha\in\LP_N\), and let \(0<s\) be such that \(\cl{Q_s}\subset W\).

For curves with the law \(P_\alpha\), the \(i\)-th \emph{strand} is the curve which starts at \(x_i\), stopped when it first hits \(\cl{Q_s}\) if it does so. So each curve that hits \(\cl{Q_s}\) carries two strands, one from each end. We explore the strands \(1,\dots,2N\) one after another. The current marks are the starting points of the strands which have not been explored, the tips of those which have been explored, and the moving tip. As long as they are different prime ends of the component of the unexplored domain which contains \(0\), the unexplored parts of the curves have the law \(P_\alpha\) in this component, by the Markov property. We say that a \emph{mark is lost} if this ceases to hold before the current strand hits \(\cl{Q_s}\) or at that time. Let \(\mathcal S\) be the event that every strand hits \(\cl{Q_s}\) and no mark is lost. On \(\mathcal S\), let \(W^{\mathrm{fin}}\) be the component containing \(0\) at the end, with the \(2N\) tips \(w_1,\dots,w_{2N}\in\partial Q_s\) as marks.

\begin{proposition}\label{pr:exact}
With \(A=A_{2N}\),
\begin{equation}\label{eq:exact}
E_\alpha\Bigl[\1_{\mathcal S}\Bigl(\frac{\CR(W)}{\CR(W^{\mathrm{fin}})}\Bigr)^AG_\alpha(W^{\mathrm{fin}};w)\Bigr]=G_\alpha(W;x).
\end{equation}
\end{proposition}

\begin{proof}
Let \(D\) be the component containing \(0\) after some of the strands have been explored and no mark has been lost. Then \(Q_s\subset D\), and the other curves have the law \(P_\alpha\) in \(D\). So it is enough to consider one step, that is, to show that \(\CR(\cdot)^{-A}G_\alpha\), restricted to the event that the strand hits \(\cl{Q_s}\) and no mark is lost, keeps its expectation when one strand \(i\) is explored in \(D\). Map \(D\) to \(\D\), with marks \(e^{i\theta_k}\). We have to show that
\begin{equation}\label{eq:one}
E_\alpha\bigl[M_\tau;\ \tau<\sigma\bigr]=M_0,\qquad M_t=e^{At}G_\alpha(\Theta_t).
\end{equation}
Here \(\tau\) is the time at which the strand hits \(\cl{Q_s}\), \(\sigma\) is the first time at which a mark is lost, and we use the notation of Proposition~\ref{pr:Z}(ii). The time is chosen such that \(e^{-t}=\CR(D_t)\). Up to time \(\tau\) the domain \(D_t\) contains the image of \(Q_s\), so \(t\le t_*\) for a constant \(t_*<\infty\). Before time \(\sigma\) the curve grows in \(D_t\), because its end point is on \(\partial D_t\).

Until time \(\sigma\) the images of the marks satisfy the Loewner equation
\[
d\Theta^k=\cot\tfrac{\Theta^k-\Theta^i}2\,dt\quad(k\ne i),\qquad
|g_t'(e^{i\theta_k})|=\exp\Bigl(-\int_0^t\frac{du}{2\sin^2((\Theta^k_u-\Theta^i_u)/2)}\Bigr),
\]
and under \(\mathbf Q\) the tip is a radial \(\SLE_\kappa(\kappa-6)\) \cite{SW}, \(d\Theta^i=\sqrt\kappa\,dB+\frac{\kappa-6}2\cot\frac{\Theta^i-\Theta^b}2\,dt\). The drift is \(\kappa\,\partial_i\log S\). A mark is lost when \(\Theta^i\) collides with one of the other \(\Theta^k\), and before that all \(\Theta^k\) are different. So \(\sigma=\sup_m\sigma_m\), where \(\sigma_m\) is the first time at which \(F_i(\Theta_t)\ge m\) with
\[
F_i=-\sum_{k\ne i}\log|s_{ik}|-2\sum_{k<l;\ k,l\ne i}\log|s_{kl}| .
\]
For a smooth function \(f\) and \(k,l\ne i\) we compute, with \(\mathcal G=\frac\kappa2\partial_i^2+\kappa(\partial_i\log S)\partial_i+\sum_{k\ne i}c_{ik}\partial_k-\sum_{k\ne i,b}\frac h{2s_{ik}^2}\),
\begin{equation}\label{eq:conj}
\cR_i(Sf)=S\,\mathcal Gf+\frac{\cR_i^{\{i,b\}}S}{S}\,Sf=S\,(\mathcal Gf-\lambda_1f),
\end{equation}
where \(\cR_i^{\{i,b\}}\) is the operator for the two marks \(i\), \(b\) only, and Lemma~\ref{le:identity} was used. For \(f=\Psi/S\) this gives \(\mathcal Gf=-(\lambda_N-\lambda_1)f=-Af\). So
\[
Y_t=e^{At}\prod_{k\ne i,b}|g_t'(e^{i\theta_k})|^h\,\frac{\Psi(\Theta_t)}{S(\Theta_t)}
\]
is a local martingale under \(\mathbf Q\) up to time \(\sigma\). It is bounded up to time \(\sigma_m\wedge\tau\). We have \(M_t=Y_t/L_t\). So by \eqref{eq:density} \(M_{t\wedge\sigma_m\wedge\tau}\) is a martingale under \(P_\alpha\). It is bounded, because the \(\theta\) with \(F_i(\theta)\le m\) form a compact set up to rotations. Hence
\begin{equation}\label{eq:split}
M_0=E_\alpha[M_\tau;\ \tau<\sigma_m]+E_\alpha[M_{\sigma_m};\ \sigma_m\le\tau].
\end{equation}
Let \(\widetilde P\) be the measure with density \(M_{\sigma_m\wedge\tau}/M_0\) with respect to \(P_\alpha\), or equivalently \(Y_{\sigma_m\wedge\tau}/Y_0\) with respect to \(\mathbf Q\). Under \(\widetilde P\) the drift of \(\Theta^i\) is \(\kappa\,\partial_i\log\Psi=-\sum_{k}c_{ik}\). With \(c_k=c_{ik}\), \(p=2N-1\) and \eqref{eq:cot}, the drift of \(F_i(\Theta_t)\) under \(\widetilde P\) is
\begin{align*}
&\frac\kappa8\sum_k(1+c_k^2)-\frac12\Bigl(\sum_kc_k\Bigr)^2-\frac12\sum_kc_k^2+\sum_{k<l}(1+c_kc_l)\\
&\qquad=\frac{\kappa p}8+\frac{p(p-1)}2-\Bigl(1-\frac\kappa8\Bigr)\sum_kc_k^2\le C_2 .
\end{align*}
Since \(F_i\ge0\), this gives \(\widetilde P(\sigma_m\le\tau)\le(F_i(\theta)+C_2t_*)/m\). So the last term in \eqref{eq:split}, which is \(M_0\widetilde P(\sigma_m\le\tau)\), tends to zero as \(m\to\infty\). The first term tends to \(E_\alpha[M_\tau;\tau<\sigma]\) by monotone convergence. This is \eqref{eq:one}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\begin{scope}
\draw[black!55] plot[smooth cycle,tension=0.7] coordinates {(2.7,0.2)(2.2,1.6)(0.9,2.45)(-0.7,2.2)(-2.2,1.9)(-2.75,0.3)(-2.2,-1.5)(-0.8,-2.4)(1.0,-2.2)(2.3,-1.4)};
\fill[cellc] (-0.7,-0.7) rectangle (0.7,0.7);
\draw (-0.7,-0.7) rectangle (0.7,0.7);
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(2.2,1.6)(1.7,1.7)(1.45,1.0)(1.0,1.15)(0.7,0.45)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-2.2,1.9)(-1.6,1.3)(-1.75,0.7)(-1.0,1.2)(-0.35,0.7)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-2.2,-1.5)(-1.5,-1.55)(-1.3,-0.7)(-0.95,-0.95)(-0.7,-0.35)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(1.0,-2.2)(0.9,-1.6)(1.3,-1.2)(0.6,-1.15)(0.3,-0.7)};
\foreach \p in {(2.2,1.6),(-2.2,1.9),(-2.2,-1.5),(1.0,-2.2)} \fill \p circle (1.6pt);
\foreach \p in {(0.7,0.45),(-0.35,0.7),(-0.7,-0.35),(0.3,-0.7)} \fill[ink] \p circle (1.8pt);
\draw[dualc,dashed] plot[smooth,tension=0.7] coordinates {(0,0)(0.2,0.25)(0.05,0.45)(0.2,0.7)(0.2,0.86)(-0.1,0.88)(-0.33,0.88)};
\fill (0,0) circle (1.2pt) node[below] {\small\(0\)};
\node at (0.42,-0.45) {\small\(Q_s\)};
\node at (2.05,-0.2) {\small\(W\)};
\node at (2.5,1.85) {\small\(x_1\)};\node at (-2.45,2.15) {\small\(x_2\)};\node at (-2.45,-1.75) {\small\(x_3\)};\node at (1.15,-2.5) {\small\(x_4\)};
\node at (0.98,0.38) {\small\(w_1\)};
\end{scope}
\begin{scope}[xshift=7.4cm,yshift=-1.5cm]
\fill[cellc] (-3,-0.9) rectangle (3,0);
\draw (-3,0)--(3,0);
\draw[black!45,dashed] (2.6,0) arc (0:180:2.6);
\draw[black!45,dashed] (0.75,0) arc (0:180:0.75);
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(-1.9,2.7)(-1.5,1.9)(-1.75,1.3)(-0.9,0.9)(-0.75,0.4)(-0.3,0)};
\draw[ink,line width=1.1pt] plot[smooth,tension=0.8] coordinates {(1.7,2.75)(1.3,2.0)(1.6,1.4)(0.8,1.0)(0.7,0.45)(0.25,0)};
\draw[dualc,line width=1.1pt,densely dotted] plot[smooth,tension=0.8] coordinates {(-2.25,2.1)(-1.8,1.7)(-2.0,1.1)(-1.2,0.75)(-0.95,0.3)};
\draw[black,line width=1.1pt,densely dotted] plot[smooth,tension=0.8] coordinates {(0.1,2.75)(-0.2,2.1)(0.2,1.5)(-0.1,0.7)};
\draw[dualc,line width=1.1pt,densely dotted] plot[smooth,tension=0.8] coordinates {(2.1,2.2)(1.65,1.95)(2.0,1.4)(1.2,0.85)(1.0,0.3)};
\fill[ink] (-0.3,0) circle (1.8pt);\fill[ink] (0.25,0) circle (1.8pt);
\node at (0,-0.4) {\small\(Q_s\)};
\end{scope}
\end{tikzpicture}
\caption{Left: the strands from the marks of \(W\), stopped on \(\partial Q_s\). A Brownian path from \(0\) (dashed) which leaves \(Q_s\) between two tips and then goes around \(Q_s\) hits a strand next to this gap. Right: two strands with tips close to each other give three alternating arms (dotted) in a half-plane.}
\label{fig:one}
\end{figure}

\begin{lemma}\label{le:gaps}
For \(\nu>0\) there is \(c(\nu)>0\), depending also on \(N\) and \(\kappa\), such that the following holds if \(Q_{2s}\subset W\). Let \(\mathcal S_\nu\) be the event that all \(2N\) strands hit \(\cl{Q_s}\) and that any two of the hitting points \(w_i\) have Euclidean distance at least \(\nu s\). Then \(P_\alpha(\mathcal S_\nu\setminus\mathcal S)=0\), and on \(\mathcal S_\nu\) we have \(\CR(W^{\mathrm{fin}})\le4\sqrt2\,s\) and \(G_\alpha(W^{\mathrm{fin}};w)\ge c(\nu)\).
\end{lemma}

\begin{proof}
\emph{One prime end at a tip.} Let \(D\) be the component containing \(0\) at a time at which some strands have been explored and no mark has been lost, and suppose that the tips found so far are different points. Then \(Q_s\subset D\), and \(\partial D\) meets \(\cl{Q_s}\) exactly in these tips. We claim that \(D\) has only one prime end at each tip \(w_k\). Otherwise there is a Jordan curve \(J\) in \(D\cup\{w_k\}\) through \(w_k\) with points of the complement of \(D\) on both sides. Then there are points of \(\partial D\) on both sides, because both sides also contain points of \(D\). The boundary of \(D\) in the sphere is connected, since \(D\) is simply connected, and it meets \(J\) only in \(w_k\). So on both sides there are points of \(\partial D\) arbitrarily close to \(w_k\). Near \(w_k\) the set \(\partial D\) is contained in the strand \(k\), because \(\partial W\) and the other explored strands have a positive distance from \(w_k\). But the strand \(k\) without its end point is connected and does not meet \(J\), so it lies on one side. This is a contradiction.

\emph{No mark is lost.} Suppose that \(\mathcal S_\nu\) occurs and that a mark is lost for the first time while the strand \(i\) is explored, at time \(\sigma\le\tau\), where \(\tau\) is the time at which it hits \(\cl{Q_s}\). Let \(D\) be the domain containing \(0\) before this strand is explored, and \(\eta_i\) the strand. Write \(D_t\) for the component of \(D\setminus\eta_i[0,t]\) which contains \(0\). It contains \(Q_s\) for \(t\le\tau\). Let \(y\) be a mark other than the moving tip. We claim that a neighbourhood of the prime end \(y\) in \(D\) is contained in \(D_\sigma\).

Let \(y=w_k\) be the tip of an explored strand. The curve \(\eta_i[0,\tau]\) meets \(\cl{Q_s}\) only in \(w_i\ne w_k\), so it has a positive distance from \(w_k\). Near \(w_k\) the boundary of \(D\) is a part of a curve, and \(D\) has only one prime end at \(w_k\). So a small neighbourhood of this prime end in \(D\) is connected, contains points of \(Q_s\subset D_\sigma\) and is not visited by \(\eta_i[0,\sigma]\). Hence it is contained in \(D_\sigma\).

Let \(y=x_k\) be the start of a strand which is not yet explored. Almost surely \(\eta_i[0,\sigma]\) does not visit a neighbourhood of the prime end \(x_k\) in \(D\). For the end point of the curve which contains \(\eta_i\) this holds because the strand hits \(\cl{Q_s}\) before the curve ends, and for the other marks because \(\SLE_\kappa\) does not hit given boundary points. Assume that this neighbourhood belongs to another component \(D'\) of \(D\setminus\eta_i[0,\sigma]\). The curves do not cross each other, so the strand \(k\) stays in \(\cl{D'}\) until it hits \(\cl{Q_s}\). If the strands \(i\) and \(k\) belong to the same curve, this is also true, because the strand \(k\) is then a part of the curve after the time \(\tau\), and the curve after time \(\sigma\) stays in the closure of the component with \(x_k\) on its boundary. Now \(D'\cap Q_s=\emptyset\), and \(\partial D'\) meets \(\cl{Q_s}\) only in tips of strands explored up to now, including \(w_i\). So \(w_k\) is one of these tips, which contradicts \(\mathcal S_\nu\). This proves the claim.

So for every mark \(y\) other than the moving tip there are two boundary arcs next to \(y\), one on each side, which belong to \(\partial D_t\) for all \(t\le\sigma\) and contain no other mark. Their harmonic measure from \(0\) in \(D_t\) is at least that in \(D_\sigma\), which is positive. Every boundary arc of \(D_t\) between two consecutive marks has an end which is not the moving tip. So for \(t<\sigma\) the harmonic measures of these arcs are bounded from below by a positive number which does not depend on \(t\), and no two of the \(\Theta^k_t\) collide at time \(\sigma\). This is a contradiction.

\emph{The conformal radius.} The tips are boundary points of \(W^{\mathrm{fin}}\) at Euclidean distance at most \(\sqrt2s\) from \(0\). The claim follows from Koebe's theorem.

\emph{The gaps.} Let \(D=W^{\mathrm{fin}}\). Let \(w,w'\) be two tips which are consecutive on \(\partial Q_s\), and \(I\) the open arc of \(\partial Q_s\) between them, which contains no other tip. Its length is at least \(\nu s\). The two segments from \(0\) to \(w\) and to \(w'\) form a crosscut of \(D\). Let \(D_1\) be the side of it that contains \(I\). The segments from \(0\) to the other tips are in the other side, and \(D\) has only one prime end at each tip. So the part of \(\partial D\) that belongs to \(D_1\) is the boundary arc between \(w\) and \(w'\), and these are consecutive marks of \(D\).

Let \(p\) be the path which goes from \(0\) straight through the midpoint of \(I\) to distance \(\nu s/20\) from \(\cl{Q_s}\) and then once around \(Q_s\) at this distance. Let \(c=1/200\). With a probability which is bounded from below by a constant that depends only on \(\nu\), a Brownian motion from \(0\) follows \(p\) up to an error of at most \(c\nu s\) and closes a loop around \(Q_s\) outside \(\cl{Q_s}\). The angle between the first part of \(p\) and each of the two segments of the crosscut is at least \(\nu/4\). So after its last visit to the disk of radius \(s/10\) around \(0\) this path does not meet the crosscut, and it stays in \(D_1\) until it leaves \(D\). Every strand joins \(\partial W\) with \(\cl{Q_s}\), and \(\partial W\) is outside \(Q_{2s}\). So the loop meets the complement of \(D\), and the path leaves \(D\) through the boundary arc between \(w\) and \(w'\). Hence the harmonic measure of this arc is bounded from below by some \(c_0(\nu)>0\). This holds for all pairs of consecutive marks. The function \(G_\alpha\) is continuous, positive and invariant under rotations, so it is bounded from below on the set of \(\theta\) for which all gaps are at least \(2\pi c_0(\nu)\).
\end{proof}

\begin{proposition}\label{pr:sle}
Let \(N\ge1\), \(A=A_{2N}\) and \(\alpha\in\LP_N\).
\begin{enumerate}[label=(\roman*)]
\item If \(Q_{2s}\subset W\), then \(P_\alpha(\mathcal S_\nu)\le C(\nu)\,(s/\CR(W))^A\), where \(C(\nu)\) depends only on \(\nu\), \(N\) and \(\kappa\).
\item If \(\cl{Q_s}\subset W\), then all \(2N\) strands hit \(\cl{Q_s}\) with probability at least \(C_N^{-1}G_\alpha(W;x)\,(s/\CR(W))^A\).
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), Proposition~\ref{pr:exact}, Lemma~\ref{le:gaps} and Lemma~\ref{le:compare} give
\[
P_\alpha(\mathcal S_\nu)\,\Bigl(\frac{\CR(W)}{4\sqrt2\,s}\Bigr)^Ac(\nu)\le G_\alpha(W;x)\le C_N .
\]
For (ii), \(Q_s\subset W^{\mathrm{fin}}\) implies \(\CR(W^{\mathrm{fin}})\ge s\). So the left side of \eqref{eq:exact} is at most \(P_\alpha(\mathcal S)(\CR(W)/s)^AC_N\).
\end{proof}

\section{Tips close to each other}

For \(0<\nu<1\) let \(\mathcal C_\delta(s,\nu)\) be the event that there are two different \((s,\frac32s)\)-strands of \(\Gamma_\delta\) whose tips have Euclidean distance at most \(\nu s\).

\begin{lemma}\label{le:close}
There is a function \(\varepsilon(\nu)\), depending only on \(q\), with \(\varepsilon(\nu)\to0\) as \(\nu\to0\), such that for every \(s>0\) and all \(\delta\le\delta_0(s,\nu)\) the conditional probability of \(\mathcal C_\delta(s,\nu)\), given the states of all edges whose tiles are not contained in \(Q_{2s}\), is at most \(\varepsilon(\nu)\).
\end{lemma}

\begin{proof}
Let \(\zeta=\nu^{1/4}\). We can assume that \(\nu\le\zeta/8\), and put \(\varepsilon(\nu)=1\) for larger \(\nu\). In the following \(C\) and \(c\) depend only on \(q\).

First suppose that one of the two tips is within distance \(\zeta s\) of a corner \(v\) of \(Q_s\). The strand starts outside \(Q_{s/2}(v)\), so it crosses \(Q_{s/2}(v)\setminus Q_{\zeta s}(v)\). It cannot cross an open circuit. By \ref{I:rsw}, applied to boxes with centre \(v\) one after another from outside to inside, the conditional probability that there is no open circuit around \(Q_{\zeta s}(v)\) in \(Q_{s/2}(v)\) is at most \(C\zeta^c\).

Now suppose that the tip \(w\) of one strand is on \(\partial Q_s\) at distance more than \(\zeta s\) from the corners, and that the tip of the other one is within \(\nu s\) of \(w\). Choose points on \(\partial Q_s\) with spacing at most \(\nu s\), at most \(10/\nu\) of them. One of them, \(w_0\), is within \(\nu s\) of \(w\). Inside \(Q_{\zeta s/2}(w_0)\) the complement of \(Q_s\) is a half-plane \(H\). Both strands start outside \(Q_{s/2}(w_0)\), end in \(\cl{Q_{2\nu s}(w_0)}\), and stay outside \(\cl{Q_s}\) before their end. So there are two disjoint arcs of loops in \(H\) which cross \(Q_{\zeta s/2}(w_0)\setminus Q_{2\nu s}(w_0)\). Call them \(\ell\) and \(\ell'\), in counterclockwise order around \(w_0\). As in the proof of Lemma~\ref{le:arms}, along each side of \(\ell\) and of \(\ell'\) runs a path of one colour in the tiles visited, and the two sides of an arc have different colours. The colours of the four paths are, in this order, \(x\bar xx\bar x\) or \(x\bar x\bar xx\), where \(x\) is primal or dual and \(\bar x\) is the other colour. In both cases there are three disjoint paths with the colours \(x\), \(\bar x\), \(x\) in this order. Up to a shift of the half-plane by at most \(2\delta\) and changes of the radii by at most \(2\delta\), this is the event in \ref{I:half}, for a half-plane which is rotated by a multiple of \(\frac\pi2\), or its dual. It depends only on edges near \(Q_{\zeta s/2}(w_0)\), and \(Q_s(w_0)\subset Q_{2s}\). We also condition on the states of the edges outside of a lattice box with centre within \(\delta\) of \(w_0\) and radius between \(s-3\delta\) and \(s-2\delta\), and apply \ref{I:mix} in this box. So the conditional probability is at most \(C(\nu/\zeta)^2\) if \(\delta\) is small.

Altogether the conditional probability is at most \(\varepsilon(\nu)=C\zeta^c+\frac{10}\nu\,C(\nu/\zeta)^2\le C(\nu^{c/4}+\nu^{1/2})\).
\end{proof}

It is important that this estimate uses a sum over all possible places. If one of the strands is given, the probability that the other one comes close to its tip need not be small, because the first strand may have come close to its own tip before.

\section{The upper bound for the loops}

Every \(\kappa\in(4,6]\) belongs to exactly one \(q\in[1,4)\) in \eqref{eq:A}. Fix \(\vartheta\in(\frac12,1)\) such that almost surely no number \(\vartheta2^{-k}\), \(k\ge0\), belongs to the set \(\mathcal E\) of Lemma~\ref{le:limit}. Put \(s_k=\vartheta2^{-k}\) and
\[
N_k=\tfrac12X(s_k,\vartheta)\qquad(k\ge1)
\]
for the loops of \(\Gamma\). By \eqref{eq:mono}, \(N_1\ge N_2\ge\cdots\), and \(N_1<\infty\).

\subsection{The partially explored ensemble}

\begin{lemma}\label{le:explore}
Let \(k\ge1\). There is a \(\sigma\)-algebra \(\cF_k\), and an \(\cF_k\)-measurable simply connected domain \(W_k\) with \(2N_k\) marks and \(Q_{s_k}\subset W_k\subset Q_\vartheta\), such that \(N_1,\dots,N_k\) are \(\cF_k\)-measurable, the marks are the tips of the \((s_k,\vartheta)\)-strands, and, given \(\cF_k\) and \(N_k=N\ge1\), the arcs of loops which start at the marks and complete the explored arcs to loops have in \(W_k\) the law \(\sum_{\alpha\in\LP_N}p_\alpha P_\alpha\) with \(\cF_k\)-measurable weights \(p_\alpha>0\). For \(m>k\), \(2N_m\) is the number of strands from the marks of \(W_k\) which hit \(\cl{Q_{s_m}}\), and the tips of the \((s_m,\vartheta)\)-strands are the points where these strands first hit \(\cl{Q_{s_m}}\).
\end{lemma}

\begin{proof}
Let \(U=Q_{s_k}\) and \(V=Q_\vartheta\), and let \(\cF_k\) be generated by the collection \(\Gamma_{\mathrm{out}}\) of all maximal arcs of loops of \(\Gamma\) which are disjoint from \(U\) and meet the complement of \(V\), whole loops included. Let \(W_k\) be the component of the complement of the closure of the union of these arcs which contains \(U\). The loops of \(\Gamma\) are dense, and all loops which do not meet \(\cl V\) belong to \(\Gamma_{\mathrm{out}}\). So \(W_k\subset V\). Let \(D^*\) be the domain in \ref{I:gmq}. If \(\cl V\subset D^*\), then the loops outside \(D^*\) do not meet \(\cl V\), and we can restrict to the loops in \(D^*\), which form a nested \(\CLE_\kappa\) in a simply connected domain. As \(\cl U\) is a compact subset of \(V\), \cite[Theorem~1.12]{AMY} applies to the pair \((U,V)\). It says that, given \(\Gamma_{\mathrm{out}}\), the remaining parts of the loops form a multichordal \(\CLE_\kappa\) in \(W_k\), whose marks are the ends of the arcs in \(\Gamma_{\mathrm{out}}\). By \cite[Theorem~1.6(iv)]{AMY} the curves between the marks have each pattern \(\alpha\) with a positive probability, and given the pattern they have the law \(P_\alpha\). (For \(N=1\) this is the definition.) So on the event \(\{\cl V\subset D^*\}\), which is determined by \(\gamma\), the conditional law of the remaining arcs, given \(\gamma\), the loops which are not contained in \(D^*\) and \(\Gamma_{\mathrm{out}}\), is the law just described. It is a function of \(\Gamma_{\mathrm{out}}\) only. The probability of this event tends to one as \(t_0\to-\infty\), so the same holds given \(\Gamma_{\mathrm{out}}\).

By the choice of \(\vartheta\) an arc in \(\Gamma_{\mathrm{out}}\) with ends has points outside \(\cl V\), it meets \(\partial U\) only at its ends, and after each end the loop enters \(U\) immediately. So following an arc from one of its ends back to its first point on \(\partial V\) gives an \((s_k,\vartheta)\)-strand, and every such strand arises once in this way. An \((s_m,\vartheta)\)-strand with \(m>k\) starts with an \((s_k,\vartheta)\)-strand, and the rest of it goes from a mark to \(\cl{Q_{s_m}}\). As \(W_k\subset Q_\vartheta\), and as by the choice of \(\vartheta\) the curves in \(\cl{W_k}\) do not touch \(\partial Q_\vartheta\), each strand from a mark that hits \(\cl{Q_{s_m}}\) arises in this way. The same argument shows that \(N_l\) for \(l\le k\) is a function of \(\Gamma_{\mathrm{out}}\).
\end{proof}

\subsection{A fixed number of strands}

\begin{lemma}\label{le:fixed}
For every \(i\ge1\) there is \(K_i\) such that for \(1\le k\le m\) and for \(\cX=\{N_1=i\}\) with \(k=1\), or \(\cX=\{N_{k-1}\ge i+1,\ N_k=i\}\) with \(k\ge2\),
\[
\Prob(\cX,\ N_m=i)\le K_i\,2^{-(m-k)A_{2i}}\,\Prob(\cX).
\]
\end{lemma}

\begin{proof}
We can assume that \(\Prob(\cX)>0\). Write \(A=A_{2i}\) and \(u_m=\Prob(\cX,N_m=i)\), so \(u_k=\Prob(\cX)\). Let \(\mathrm{Sep}_m\) be the event that the tips of any two different \((s_m,\vartheta)\)-strands have Euclidean distance at least \(\nu s_m\).

Let \(m>k\). On \(\cX\cap\{N_m=i\}\cap\mathrm{Sep}_m\) all \(2i\) strands from the marks of \(W_k\) hit \(\cl{Q_{s_m}}\), in points with distance at least \(\nu s_m\). As \(Q_{2s_m}\subset Q_{s_k}\subset W_k\) and \(\CR(W_k)\ge s_k\), Lemma~\ref{le:explore} and Proposition~\ref{pr:sle}(i) give
\begin{equation}\label{eq:sepbound}
\Prob(\cX,\ N_m=i,\ \mathrm{Sep}_m)\le C(\nu)\,2^{-(m-k)A}\,\Prob(\cX).
\end{equation}

Next we show that
\begin{equation}\label{eq:nosep}
\Prob(\cX,\ N_m=i,\ \mathrm{Sep}_m^c)\le\varepsilon(2\nu)\,u_{m-1}.
\end{equation}
Let \(\Gamma_\delta\to\Gamma\) almost surely as in \ref{I:oai}, and define \(N^\delta_l=\frac12X_\delta(s_l,\vartheta)\) and \(\cX^\delta\) for the loops of \(\Gamma_\delta\). By Lemma~\ref{le:limit} and the choice of \(\vartheta\), for all small \(\delta\) we have \(N^\delta_l=N_l\) for \(l\le m\), and the tips of the \((s_m,\vartheta)\)-strands converge. On the event in \eqref{eq:nosep} there are two tips with distance less than \(\nu s_m\). So for small \(\delta\) the event \(\mathcal C_\delta(s_m,2\nu)\) occurs, because an \((s_m,\vartheta)\)-strand contains an \((s_m,\frac32s_m)\)-strand with the same tip. The event \(\cX^\delta\cap\{N^\delta_{m-1}=i\}\) is determined by the states of the edges whose tiles are not contained in \(Q_{s_{m-1}}=Q_{2s_m}\), because the strands in question are outside \(Q_{s_{m-1}}\) and run only through such tiles. So by Lemma~\ref{le:close} the left side of \eqref{eq:nosep} is at most
\[
\liminf_{\delta\to0}\phi_\delta\bigl(\cX^\delta,\ N^\delta_{m-1}=i,\ \mathcal C_\delta(s_m,2\nu)\bigr)\le\varepsilon(2\nu)\lim_{\delta\to0}\phi_\delta(\cX^\delta,\ N_{m-1}^\delta=i)=\varepsilon(2\nu)\,u_{m-1}.
\]

Now choose \(\nu\) such that \(\varepsilon(2\nu)\le2^{-A-1}\). By \eqref{eq:sepbound} and \eqref{eq:nosep}, \(v_m=2^{(m-k)A}u_m/\Prob(\cX)\) satisfies \(v_m\le C(\nu)+\frac12v_{m-1}\) and \(v_k=1\). So \(v_m\le2C(\nu)+1\).
\end{proof}

\subsection{Proof of the upper bound in Theorem~\ref{th:cle}}\label{sec:upper}

Let \(j\ge1\), \(A=A_{2j}\) and \(\epsilon_0=\frac12(A_{2j+2}-A_{2j})>0\). For \(i\ge j\) put \(\mu_i=A+\epsilon_0(1-2^{-(i-j)})\). Then \(\mu_j=A\), \(\mu_i<\mu_{i+1}\) and \(\mu_i\le A_{2i}\), since \(\mu_i<A+\epsilon_0<A_{2j+2}\le A_{2i}\) for \(i>j\). We claim that for every \(i\ge j\) there is \(K_i'\) with
\begin{equation}\label{eq:claim}
\Prob(N_m\ge i)\le K_i'\,2^{-m\mu_i}\qquad(m\ge1).
\end{equation}
By \ref{I:many} and Lemma~\ref{le:limit}, \(\Prob(N_m\ge J)\le C'(2J)\,2^{-m\lambda(2J)}\), and there is \(J>j\) with \(\lambda(2J)\ge A+\epsilon_0\). So \eqref{eq:claim} holds for \(i=J\). Suppose that it holds for \(i+1\), where \(j\le i<J\). If \(N_m=i\), let \(k\) be the smallest index with \(N_k=i\). By Lemma~\ref{le:fixed}
\begin{align*}
\Prob(N_m\ge i)&\le\Prob(N_m\ge i+1)+K_i2^{-(m-1)A_{2i}}+\sum_{k=2}^mK_i2^{-(m-k)A_{2i}}\,\Prob(N_{k-1}\ge i+1)\\
&\le K'_{i+1}2^{-m\mu_{i+1}}+K_i2^{-(m-1)\mu_i}+K_iK_{i+1}'\sum_{k=2}^m2^{-(m-k)\mu_i-(k-1)\mu_{i+1}} .
\end{align*}
The last sum is at most \(2^{-(m-1)\mu_i}\sum_{k\ge2}2^{-(k-1)(\mu_{i+1}-\mu_i)}\). This proves \eqref{eq:claim} for \(i\), and so for \(i=j\).

Let \(0<s\le\frac12\) and choose \(m\ge1\) with \(2^{-m-1}<s\le2^{-m}\). By scale invariance and \eqref{eq:mono}
\[
\Prob(X(s,1)\ge2j)=\Prob(X(\vartheta s,\vartheta)\ge2j)\le\Prob(N_m\ge j)\le K'_j2^{-mA}\le K_j'(2s)^A. \qed
\]

\section{The lower bound for the loops}\label{sec:lower}

\begin{lemma}\label{le:positive}
\(\Prob(N_1\ge j)>0\) for every \(j\ge1\).
\end{lemma}

\begin{proof}
Choose \(2j\) disjoint thin tubes, each of which crosses a neighbourhood of \(\cl{Q_\vartheta}\setminus Q_{s_1}\). By \ref{I:rsw}, positive association and a chain of boxes, the \(i\)-th tube is crossed by an open path, or for even \(i\) by a dual-open path, with a conditional probability that is bounded from below uniformly in \(\delta\) and in the states of the edges outside the tube. So with a probability bounded from below there are \(2j\) alternating arms between \(\partial Q_{s_1-10\delta}\) and \(\partial Q_{\vartheta+10\delta}\). By Lemma~\ref{le:arms} \(X_\delta(s_1,\vartheta)\ge2j\) on this event. Now use Lemma~\ref{le:limit}.
\end{proof}

\begin{lemma}\label{le:away}
Let \(\eta\) be a chordal \(\SLE_\kappa\), \(4<\kappa<8\), in a simply connected domain \(W\) between two prime ends \(x\) and \(y\). Let \(J\) be a compact subarc of one of the two open boundary arcs between \(x\) and \(y\). Then \(\eta\cap J=\emptyset\) with positive probability.
\end{lemma}

\begin{proof}
By conformal invariance and reflection we can take \(W=\Hh\), \(x=0\), \(y=\infty\) and \(J=[r,1]\) with \(0<r<1\). Let \(p(r)\) be the probability. Since \(\eta\) almost surely does not hit \(1\), \(p(r)\to1\) as \(r\to1\). Let \(g_t\) be the Loewner maps and \(U_t\) the driving function. For every \(r\), with positive probability \(U\) moves so far to the left, before \(r\) is swallowed, that \((g_t(r)-U_t)/(g_t(1)-U_t)\) comes as close to one as we like. Up to this time \(\eta\) does not hit \([r,1]\). So \(p(r)>0\) by the Markov property and scaling.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:cle}]
By Lemma~\ref{le:positive} there is \(n\ge j\) with \(\Prob(N_1=n)>0\). Work on this event and use Lemma~\ref{le:explore} with \(k=1\). Fix a pattern \(\alpha\in\LP_n\). It has positive conditional probability.

If \(n>j\), then \(\alpha\) contains a link between two neighbouring marks. Let \(\eta\) be the corresponding curve. By Lemma~\ref{le:peel} below, after a conformal map to \(\D\), its law under \(P_\alpha\) has a density with respect to \(\SLE_\kappa\) which is positive on the event that every other link has both ends on the boundary of one component of the complement of \(\eta\). By Lemma~\ref{le:away} with positive probability all other marks are on the boundary of one component \(W'\) of \(W_1\setminus\eta\). By Lemma~\ref{le:peel} the other curves then have the law \(P_{\alpha'}\) in \(W'\), where \(\alpha'\) is \(\alpha\) without the link. Repeat this \(n-j\) times. So with positive probability there is a component \(W'\) of the complement of \(n-j\) of the curves in \(W_1\), such that given these \(n-j\) curves and \(\cF_1\) the other \(j\) curves have the law \(P_{\alpha'}\) in \(W'\), for some \(\alpha'\in\LP_j\) with \(2j\) of the marks. The set \(W'\) is open and not empty. So there are a point \(z\in Q_\vartheta\) with rational coordinates and a number \(l\) such that the event \(E\) that all this occurs and \(\cl{Q_{2^{-l}}(z)}\subset W'\) has positive probability.

Let \(s\le2^{-l}\). By Proposition~\ref{pr:sle}(ii) with \(z\) in place of \(0\), given \(E\) all \(2j\) strands from the marks of \(W'\) hit \(\cl{Q_s(z)}\) with a conditional probability of at least \(Ys^{A_{2j}}\), where \(Y>0\) is random and does not depend on \(s\). So this happens with probability at least \(cs^{A_{2j}}\), where \(c=\E[\1_EY]>0\). In this case there are \(2j\) different arcs of loops which join \(\partial Q_\vartheta\) with \(\cl{Q_s(z)}\), each of them made of an \((s_1,\vartheta)\)-strand and a strand from its tip. Let \(d>0\) be the distance of \(z\) from \(\partial Q_\vartheta\). Each of these arcs contains a crossing of \(Q_d(z)\setminus\cl{Q_s(z)}\). By translation and scale invariance, \(\Prob(X(s/d,1)\ge2j)\ge cs^{A_{2j}}\) for \(s\le2^{-l}\). For \(s/d\) above a positive number and at most \(\frac12\) the lower bound follows from \eqref{eq:mono}.
\end{proof}

\section{Proof of Theorem~\ref{th:main}}

\paragraph{Fixed ratio.} Let \(0<\rho\le\frac14\) and \(\delta=1/R\). By Lemma~\ref{le:arms} and \eqref{eq:mono}, for large \(R\)
\[
\phi_\delta\bigl(X_\delta(\tfrac12\rho,2)\ge2j\bigr)\le\pi_{2j}(\rho R,R)\le\phi_\delta\bigl(X_\delta(\tfrac43\rho,\tfrac34)\ge2j\bigr).
\]
By \eqref{eq:semi} the upper limit of the right side is at most \(\Prob(X(\frac32\rho,\frac7{10})\ge2j)\), which is \(\Prob(X(\frac{15}7\rho,1)\ge2j)\) by scaling. For \(\rho\le\frac7{30}\) this is at most \(C\rho^{A_{2j}}\) by Theorem~\ref{th:cle}, and for larger \(\rho\) there is nothing to show if \(C\) is large. The lower limit of the left side is at least \(\Prob(X(\frac13\rho,3)\ge2j)=\Prob(X(\frac19\rho,1)\ge2j)\ge c\rho^{A_{2j}}\). This is \eqref{eq:fixed}.

\paragraph{Upper bound.} Write \(A=A_{2j}\) and let \(0<\epsilon<A\). Radii are rounded to integers where necessary. Choose \(\rho<\frac18\) so small that \(2C_{\mathrm{mix}}C(2\rho)^A\le\rho^{A-\epsilon}\), with \(C\) from \eqref{eq:fixed}. By \eqref{eq:fixed} there is \(R_0\) with \(\pi_{2j}(\rho n+1,n/2)\le2C(2\rho)^A\) for \(n\ge R_0\). Let \(r\ge r_j\), \(R\ge R_0\), and let \(m\) be the largest integer with \(\rho^mR\ge\max(r,\rho R_0)\). If \(\mathcal A_{2j}(r,R)\) occurs, then \(\mathcal A_{2j}(\rho^{i+1}R+1,\frac12\rho^iR)\) occurs for \(0\le i<m\). This event depends only on edges in \(\Lambda_{\rho^iR/2}\) which are not in \(\Lambda_{\rho^{i+1}R}\). Reveal the edges from outside to inside and apply \ref{I:mix} in the boxes \(\Lambda_{\rho^iR}\). This gives
\[
\pi_{2j}(r,R)\le\prod_{i=0}^{m-1}C_{\mathrm{mix}}\,\pi_{2j}(\rho^{i+1}R+1,\tfrac12\rho^iR)\le\rho^{m(A-\epsilon)}\le C_\epsilon\Bigl(\frac rR\Bigr)^{A-\epsilon}.
\]
In the last step we used \(\rho^{m+1}R<\max(r,\rho R_0)\le(1+\rho R_0)r\). For \(R<R_0\) the bound is trivial if \(C_\epsilon\) is large.

\paragraph{Lower bound.} Let \(\epsilon>0\), and let \(c\) be the smaller one of the constants in \eqref{eq:fixed} and \ref{I:quasi}. Choose \(\rho\le\frac14\) with \(\frac12c^2\rho^A\ge\rho^{A+\epsilon}\) such that \(1/\rho\) is an integer, and \(R_1\ge r_j\) with \(\pi_{2j}(\rho n,n)\ge\frac12c\rho^A\) for \(n\ge R_1\). Let \(r\ge r_j\), \(r'=\max(r,R_1)\), and \(R\ge r'\). Let \(m\) be the smallest integer with \(\rho^{-m}r'\ge R\). By \ref{I:quasi}
\[
\pi_{2j}(r,R)\ge\pi_{2j}(r,\rho^{-m}r')\ge c\,\pi_{2j}(r,r')\prod_{i=1}^mc\,\pi_{2j}(\rho^{-i+1}r',\rho^{-i}r')\ge c\,\pi_{2j}(r,r')\,\rho^{m(A+\epsilon)} .
\]
There are only finitely many pairs \((r,r')\) with \(r<r'\), and for them \(\pi_{2j}(r,r')>0\). For \(r=r'\) leave out this factor. The same applies to the finitely many pairs with \(r\le R<R_1\). As \(\rho^{-m+1}r'<R\), we get \(\pi_{2j}(r,R)\ge c_\epsilon(r/R)^{A+\epsilon}\) for all \(R\ge r\ge r_j\).

Since \(\epsilon\) is arbitrary, the two bounds prove Theorem~\ref{th:main}. \qed

\appendix
\section{Pure partition functions}

We prove Proposition~\ref{pr:Z}. The arguments in the first three steps are taken from \cite[Appendix]{PeiP}.

\paragraph{Definition.} Let \(\Omega\) be a simply connected domain whose boundary is smooth near its marks, and let \(H_\Omega(x,y)\) be the boundary Poisson kernel, normalized such that \(H_{\D}(e^{iu},e^{iv})=|2\sin\frac{u-v}2|^{-2}\). It satisfies \(H_\Omega(x,y)=|\varphi'(x)\varphi'(y)|\,H_{\varphi(\Omega)}(\varphi(x),\varphi(y))\) for conformal maps \(\varphi\), and \(H_{\Omega'}\le H_\Omega\) if \(\Omega'\subset\Omega\) agree near \(x\) and \(y\). For a link \(e=\{a,b\}\) of \(\alpha\) let \(\eta\) be a chordal \(\SLE_\kappa\) in \(\Omega\) between \(x_a\) and \(x_b\), and let \(\mathcal M_\alpha(\eta)\) be the event that for every other link both ends are on the boundary of one component of \(\Omega\setminus\eta\). Define recursively \(\cZ_\emptyset=1\) and
\begin{equation}\label{eq:cascade}
\cZ_\alpha(\Omega;x)=H_\Omega(x_a,x_b)^h\,\E\Bigl[\1_{\mathcal M_\alpha(\eta)}\prod_C\cZ_{\alpha_C}(C)\Bigr],
\end{equation}
where \(C\) runs over the components of \(\Omega\setminus\eta\) with marks on the boundary, and \(\alpha_C\) consists of the links in \(C\). Almost surely \(\eta\) does not hit the other marks, so near them \(\partial C\) is a part of \(\partial\Omega\). For \(\Omega=\D\) and \(x_k=e^{i\theta_k}\) we write \(\cZ_\alpha(\theta)\).

\begin{lemma}\label{le:peel}
The right side of \eqref{eq:cascade} does not depend on the choice of \(e\), and for every link \(e\) of \(\alpha\)
\begin{equation}\label{eq:peel}
\cZ_\alpha(\Omega;x)\,P_\alpha(d\eta_1\cdots d\eta_N)=H_\Omega(x_a,x_b)^h\,\SLE_\Omega(d\eta_e)\,\1_{\mathcal M_\alpha(\eta_e)}\prod_C\cZ_{\alpha_C}(C)\,P_{\alpha_C}(\,\cdot\,).
\end{equation}
\end{lemma}

\begin{proof}
We use induction on \(N\). For \(N=1\) there is nothing to show. Let \(N=2\) and let \(f\) be the other link. By \cite[Propositions~3.6 and 6.10]{WuH} the marginal law of \(\eta_e\) under \(P_\alpha\) is \(\SLE_\kappa\) weighted by a constant times \(H_C(f)^h\) on \(\mathcal M_\alpha(\eta_e)\), where \(C\) is the component with the ends of \(f\) on its boundary. So the measures
\begin{equation}\label{eq:pair}
H_\Omega(e)^h\,\SLE_\Omega(d\eta_e)\,\1_{\mathcal M_\alpha(\eta_e)}\,H_C(f)^h\,\SLE_C(d\eta_f)
\end{equation}
for \((e,f)\) and for \((f,e)\) are both multiples of \(P_\alpha\). The mass of \eqref{eq:pair} is \(H_\Omega(e)^hH_\Omega(f)^h\) times a function of the cross-ratio of the four marks. Relabelling them by \(i\mapsto i+2\) exchanges \(e\) and \(f\) and preserves the cross-ratio. So both masses are equal, the measure \eqref{eq:pair} is symmetric in \(e\) and \(f\), and both claims follow.

Let \(N\ge3\), and let \(\mu_e\) be the right side of \eqref{eq:peel}. Its mass is the right side of \eqref{eq:cascade}, which is finite by \eqref{eq:Zbound} for smaller \(N\). Let \(f\ne e\) be another link. By the induction hypothesis in the component \(C\) which contains \(f\),
\[
\mu_e=\mu_{e,f}(d\eta_e\,d\eta_f)\cdot\1\{\text{no other link is split by }\eta_e\text{ and }\eta_f\}\cdot\prod\cZ P,
\]
where \(\mu_{e,f}\) is the measure \eqref{eq:pair} for the two links alone, and the product is over the components of \(\Omega\setminus(\eta_e\cup\eta_f)\) with marks. This is symmetric in \(e\) and \(f\), so \(\mu_e=\mu_f\). Given \(\eta_e\), the measure \(\mu_e\) is invariant under resampling any other curve as an \(\SLE_\kappa\) in its domain. Since \(\mu_e=\mu_f\), it is also invariant under resampling \(\eta_e\). By the uniqueness of \(P_\alpha\), \(\mu_e\) is a multiple of \(P_\alpha\).
\end{proof}

\paragraph{Bounds and covariance.} By induction, \(\cZ_\alpha(\Omega;x)=\prod_k|\varphi'(x_k)|^h\,\cZ_\alpha(\varphi(\Omega);\varphi(x))\) for conformal maps \(\varphi\) which are smooth near the marks. This gives the invariance under rotations. As \(h\ge0\) and \(H_C\le H_\Omega\),
\begin{equation}\label{eq:Zbound}
\cZ_\alpha(\Omega;x)\le\prod_{\{a,b\}\in\alpha}H_\Omega(x_a,x_b)^h .
\end{equation}
Also \(\cZ_\alpha>0\). To see this, choose for \(e\) a link between neighbouring marks, which exists. By Lemma~\ref{le:away} the event \(\mathcal M_\alpha(\eta)\) has positive probability, and on it the product in \eqref{eq:cascade} is positive by induction.

\paragraph{Continuity.} Let \(\theta^n\to\theta\) in \(\mathcal T_{2N}\), and let \(\varphi_n\) be M\"obius maps of \(\D\) with \(\varphi_n(e^{i\theta_a})=e^{i\theta^n_a}\), \(\varphi_n(e^{i\theta_b})=e^{i\theta^n_b}\) and \(\varphi_n\to\mathrm{id}\). Then \(\varphi_n(\eta)\) is an \(\SLE_\kappa\) between the new marks. By covariance, the variable in \eqref{eq:cascade} for \(\varphi_n(\eta)\) and \(\theta^n\) is, up to a factor which tends to one, that for \(\eta\) and the marks \(y^n_k=\varphi_n^{-1}(e^{i\theta_k^n})\to e^{i\theta_k}\). For fixed \(\eta\) and large \(n\) these marks are on the boundary of the same components as the \(e^{i\theta_k}\), and by induction the partition functions of the components converge. They are bounded by \eqref{eq:Zbound} with \(H_C\le H_{\D}\). So \(\cZ_\alpha\) is continuous by dominated convergence.

\paragraph{The density.} We prove (ii). Let \(e=\{i,b\}\), and let \(\mathbf Q\), \(\eta\), \(g_t\) and \(\Theta_t\) be as in Proposition~\ref{pr:Z}. Let \(\Xi=\1_{\mathcal M_\alpha(\eta)}\prod_C\cZ_{\alpha_C}(C)\). By Lemma~\ref{le:peel} the law of \(\eta\) under \(P_\alpha\) has the density \(\Xi/\mathbf Q[\Xi]\) with respect to \(\mathbf Q\), and \(\mathbf Q[\Xi]=\cZ_\alpha(\theta)/S(\theta)\). Suppose that all marks are on \(\partial D_t\). Then the rest of \(\eta\) is an \(\SLE_\kappa\) in \(D_t\) from the tip to \(e^{i\theta_b}\), the event \(\mathcal M_\alpha(\eta)\) and the components with marks are determined by it and by \(D_t\), and by covariance
\begin{equation}\label{eq:cond}
\mathbf Q[\Xi\mid\cF_t]=\prod_{k\ne i,b}|g_t'(e^{i\theta_k})|^h\,\frac{\cZ_\alpha(\Theta_t)}{S(\Theta_t)}=L_t .
\end{equation}
This is \eqref{eq:density}.

\paragraph{The differential equation.} We prove (i) and the smoothness. Let \(f=\cZ_\alpha/S\), and let \(\mathcal G\) be the operator in the proof of Proposition~\ref{pr:exact}. Let \(\varphi\) be a smooth function with compact support in \(\mathcal T_{2N}\), let \(K\) be a compact neighbourhood of its support, and let \(\varsigma\) be the exit time from \(K\) of the process \(\Theta\) under \(\mathbf Q\). By \eqref{eq:cond}
\[
f(\theta)=\E_\theta\Bigl[\exp\Bigl(-\int_0^{t\wedge\varsigma}\sum_{k\ne i,b}\frac h{2s_{ik}(\Theta_u)^2}\,du\Bigr)f(\Theta_{t\wedge\varsigma})\Bigr],\qquad\theta\in K .
\]
On the support of \(\varphi\) the probability that \(\varsigma\le t\) is \(O(t^2)\), uniformly. Extend the coefficients of \(\mathcal G\) from \(K\) to smooth bounded functions with bounded derivatives on \(\R^{2N}\), let \(\mathcal U_t\) be the corresponding Feynman--Kac semigroup, and let \(f=0\) outside \(K\). Then \(f=\mathcal U_tf+O(t^2)\) on the support of \(\varphi\), so \(\int f\varphi=\int f\,\mathcal U_t^*\varphi+O(t^2)\). For the smooth function \(\varphi\) we have \(\mathcal U_t^*\varphi=\varphi+t\,\mathcal G^*\varphi+O(t^2)\) in \(L^1\). Hence \(\int f\,\mathcal G^*\varphi=0\), that is, \(\mathcal Gf=0\) in the sense of distributions. By \eqref{eq:conj}, which holds for distributions, \(\cR_i\cZ_\alpha=-\lambda_1\cZ_\alpha\) in the sense of distributions. This is true for every \(i\), because every \(i\) belongs to a link. The sum over \(i\) is the equation in (i). The operator \(\sum_i\cR_i\) is elliptic with smooth coefficients. So \(\cZ_\alpha\), which is continuous, is smooth and satisfies the equation. This completes the proof of Proposition~\ref{pr:Z}. \qed

\section*{AI assistance}
AI tools were used to develop the proof, search the literature, check the identities of Section~\ref{sec:sle} numerically, carry out separate informal checks of the argument and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}